\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in,top=1.01in,bottom=1.00in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{164F64}
\hypersetup{linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Quantum memory thresholds for delayed parity tests},
 pdfauthor={Ryan Werner Bastek}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\trans}{\mathsf T}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\op}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\Ch}{\mathcal N}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Quantum memory thresholds for delayed parity tests\par}
\vspace{10pt}
{\large Ryan Werner Bastek\par}
\vspace{2pt}
{\small \href{https://orcid.org/0009-0006-1988-7715}{ORCID 0009-0006-1988-7715}\par}
\vspace{4pt}
January 3, 2027
\end{center}
\begin{abstract}
An encoder receives half of a maximally entangled state. After a delay, a decoder learns which of $n$ commuting binary parities a verifier will omit when testing the returned system against the reference. We construct a family of entanglement-breaking channels whose parity laws admit a common joint distribution. For any $h$ allowed omissions, classical memory alone suffices exactly up to visibility $(n-1)/(n-h+\sqrt{h(h-1)})$. Above this threshold, with classical memory freely available, the minimum quantum memory is one qubit. The threshold is the same for matching the retained means, reproducing the joint laws and implementing the channels on arbitrary inputs. At suitable visibility every proper subfamily admits a classical encoder while the full family requires quantum memory. For $n\ge3$, all finite-outcome measurements on the output alone can nevertheless be simulated from a single input measurement, with postprocessing that may depend on the whole requested measurement. We also determine the minimum mutual information between a uniform choice and a classical label in a relaxed model and show how an accessible earlier record can increase this cost.
\end{abstract}

\section{Introduction}

Suppose a laboratory must decide what to keep from a quantum input before it knows which test will be made. Each test, announced in advance, might require only a measurement and a classical record. The difficulty is to choose one measurement that will serve every announcement. How much of the output must a verifier examine to detect this difficulty?

Consider three commuting comparisons. The laboratory learns which one to omit, returns a system and leaves the other two comparisons to the verifier. For every omission the desired law is
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Retained signs & $++$ & $+-$ & $-+$ & $--$ \\
\midrule
Probability & $1/2$ & $1/4$ & $1/4$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
A printer could sample uniformly from $+++,\;{++-},\;{+-+},\;{-++}$ and suppress the omitted entry. The verifier instead measures the returned system jointly with a protected reference. For the comparisons defined below, even a decoder free to prepare a different system for each omission cannot meet this specification from a common classical record.

\subsection{The delayed test}

Write $[n]=\{1,\ldots,n\}$, $n\ge2$, $m=\lceil n/2\rceil$ and $k=2^m$. Use the first $n$ of the following $2m$ Hermitian unitaries on $m$ qubits, with $1\le a\le m$ and $X_{\rm P},Y_{\rm P},Z_{\rm P}$ the Pauli matrices.
\begin{align*}
 G_{2a-1}&=Z_{\rm P}^{\otimes(a-1)}\otimes X_{\rm P}\otimes I^{\otimes(m-a)},&
 G_{2a}&=Z_{\rm P}^{\otimes(a-1)}\otimes Y_{\rm P}\otimes I^{\otimes(m-a)} .
\end{align*}
The source prepares $\ket{\Phi}=k^{-1/2}\sum_{b=1}^k\ket b_R\ket b_A$. It isolates $R$ and supplies $A$ to the encoder. An independently chosen index $i$ reaches the decoder after encoding. The decoder returns a $k$-dimensional system $B$. The trusted verifier jointly measures the retained observables
\begin{equation}\label{eq:parities}
 S_j=G_j^{\trans}\otimes G_j\quad\text{on }R\otimes B,\qquad j\ne i .
\end{equation}
Transposes refer to the source basis. The two local anticommutations cancel, so all $n$ observables commute. At visibility $0\le v\le1$ the target law of the retained signs is
\begin{equation}\label{eq:target}
 p_i^v(s_{-i})=2^{1-n}\left(1+\frac{v}{n-1}\sum_{j\ne i}s_j\right),
 \qquad s_j\in\{-1,1\}.
\end{equation}
Here $s_{-i}$ deletes coordinate $i$. Each retained mean is $v/(n-1)$ and every higher retained product moment vanishes. Uniform noise has weight $1-v$.

A memory of dimension $D$ allows an encoding instrument $\{\mathcal E_\lambda\}$ with quantum output of dimension at most $D$ and an unrestricted classical label $\lambda$. The decoder applies a channel $\mathcal D_{i,\lambda}$ to that output. Thus the implemented channels have the form
\begin{equation}\label{eq:factor}
 \mathcal M_i=\sum_\lambda \mathcal D_{i,\lambda}\circ\mathcal E_\lambda .
\end{equation}
Sums may be integrals. There is no other quantum link across the delay, including pre-shared entanglement. Neither device has access to $R$. Dimension one means a single early positive operator-valued measure (POVM) followed by preparation of a state depending on its outcome and $i$.

For a channel $\Ch$ write $J(\Ch)=(\id\otimes\Ch)(\op{\Phi})$. Our target channels $\Ch_i^v$ have normalized Choi matrices
\begin{equation}\label{eq:choi}
 J_i^v=\frac1{k^2}\left(I+\frac{v}{n-1}\sum_{j\ne i}S_j\right).
\end{equation}
Section~\ref{sec:criterion} verifies that each is entanglement breaking and realizes \eqref{eq:target}.

\begin{theorem}\label{thm:main}
Let $H\subseteq[n]$ be any nonempty set of allowed omissions and put $h=|H|$. The minimum quantum dimension in \eqref{eq:factor}, with unrestricted classical memory, is
\begin{equation}\label{eq:cut}
 D_{\min}=\begin{cases}1 & 0\le v\le v_h,\\ 2 & v_h<v\le1,\end{cases}
 \qquad v_h=\frac{n-1}{n-h+\sqrt{h(h-1)}} .
\end{equation}
The formula holds for each of three tasks, in order of increasing requirements.
\begin{enumerate}
 \item Match only the means of the retained parities for each $i\in H$.
 \item Reproduce the complete laws \eqref{eq:target} for $i\in H$.
 \item Implement the channels \eqref{eq:choi} for $i\in H$ on all inputs.
\end{enumerate}
\end{theorem}

The thresholds decrease strictly from $v_1=1$ to $v_n=\sqrt{(n-1)/n}$. For $v_n<v\le v_{n-1}$, classical memory suffices for each proper subfamily but the full family requires quantum memory. The encoder may change with the subfamily. At $n=3$, $v=0.82$ lies between $\sqrt{2/3}$ and $2/(1+\sqrt 2)$. At $v=1$ already two distinct omissions require a qubit. These are different regimes of the same family.

\subsection{Relation to earlier work}

Kunjwal, Heunen and Fritz \cite[p.~3]{khf} constructed noisy anticommuting measurements for which every proper subfamily is jointly measurable while the entire family is incompatible. Their $h$-measurement threshold is $1/\sqrt h$. Here the parities commute and the restriction falls on the common encoder.

Ioannou et al.\ \cite[Eq.~(1)]{ioannou} studied compression for a family of measurements with free classical communication. With a one-dimensional quantum register their condition reduces to joint measurability. Equation~\eqref{eq:factor} is the channel analogue, called joint $D$-factorizability by Kim et al.\ \cite[Definition~5.2]{kim}. Their pair of mutually unbiased pinching channels can require the full input dimension \cite[Theorem~7.6]{kim}. For the family here, a qubit and a classical label suffice at every size. The retained means certify the channel threshold.

We use the measure-and-prepare characterization of entanglement-breaking channels \cite[Theorem~4]{hsr}. Channels derived from one POVM are compatible by preparing the tensor product of the conditional outputs \cite[Proposition~14(1)]{gps}. Girard, Pl\'avala and Sikora \cite[Example~15]{gps} also exhibit two compatible entanglement-breaking channels with no measure-and-prepare joint channel. Both references use the arXiv numbering. For verification of quantum memories see \cite{rosset}.

Our calculation uses the unit ball of anticommuting expectations \cite[Lemma~1]{ww}. McNulty, Facchi and Pascazio \cite[Theorem~1, Eq.~(14)]{mfp} characterize joint measurability of noisy Pauli observables by ensemble averages of absolute expectations. We compare this with \eqref{eq:crit}. The Clifford-diagonal states in Section~\ref{sec:joint} have precedents in \cite[Sec.~4.2]{js}. Section~\ref{sec:single} uses the compatibility threshold for noisy qubit POVMs \cite{renner,zc} to separate simulating output statistics from returning a physical state.

\section{A criterion for one classical encoder}\label{sec:criterion}

For real $u\in\R^n$, anticommutation gives $(\sum_j u_jG_j)^2=\|u\|_2^2 I$. Thus the vector of expectations of the $G_j$ in any state has Euclidean norm at most one. Conversely, every $u$ in the unit ball is realized by
\[
 \rho(u)=\frac1k\left(I+\sum_j u_jG_j\right).
\]
The same statements hold with transposed generators. Every nonempty product of distinct generators is traceless. For even length, conjugate by a factor in the product. For odd length, conjugate by a generator of the full $2m$-tuple outside the product. In both cases the sign reverses. Consequently the products indexed by distinct subsets are Hilbert--Schmidt orthogonal. This choice of representation matters for odd $n$.

For each $j$ let $\mathcal A_j$ measure $G_j$ and, on outcome $b=\pm1$, prepare $\rho(b e_j)$, where $e_j$ denotes a coordinate vector. Then
\[
 J(\mathcal A_j)=\frac1k\sum_{b=\pm1}\frac{I+bG_j^{\trans}}2\otimes\rho(b e_j)
 =\frac{I+S_j}{k^2}.
\]
At $v=1$, averaging these channels over $j\ne i$ gives \eqref{eq:choi}. At lower visibility mix in replacement by $I/k$. All the channels are entanglement breaking. Expanding the product of the spectral projections $(I+s_jS_j)/2$ gives \eqref{eq:target} by orthogonality.

\begin{proposition}\label{prop:ellipsoid}
Prescribe real numbers $c_{ij}$ for $i\in H$, $j\ne i$. Let $\Delta_n$ denote the probability simplex on $[n]$. One classical encoder can match these retained means if and only if there is a probability vector $w\in\Delta_n$ with
\begin{equation}\label{eq:crit}
 \sum_{j\ne i}\frac{c_{ij}^2}{w_j}\le1\quad(i\in H).
\end{equation}
Use $0/0=0$ and interpret a positive numerator over zero as infinity. Whenever this holds, the same resource suffices to implement the Choi matrices $k^{-2}(I+\sum_{j\ne i}c_{ij}S_j)$.
\end{proposition}

\begin{proof}
A classical encoder gives precisely the states
\begin{equation}\label{eq:model}
 J(\mathcal M_i)=\sum_\lambda p_\lambda\rho_\lambda\otimes\sigma_{i\lambda},
 \qquad \sum_\lambda p_\lambda\rho_\lambda=I/k .
\end{equation}
Indeed the input effects are $k p_\lambda\rho_\lambda^{\trans}$. Write
$r_j=\Tr(\rho_\lambda G_j^{\trans})$ and $b_{ij}=\Tr(\sigma_{i\lambda}G_j)$, suppressing the label. Both $r$ and $b_i$ have norm at most one. Since $c_{ij}=\E[r_j b_{ij}]$, Cauchy--Schwarz gives $c_{ij}^2\le\E[r_j^2]\E[b_{ij}^2]$. Increase the numbers $\E[r_j^2]$ if needed to obtain a probability vector $w$. Summing gives \eqref{eq:crit}.

Conversely choose independent uniform signs $z_j$ and set
\[
 r_j=z_j\sqrt{w_j},\qquad b_{ij}=
 \begin{cases}z_j c_{ij}/\sqrt{w_j}&j\ne i,\ w_j>0,\\0&\text{otherwise}.\end{cases}
\]
Use $\rho(r)^{\trans}$ and $\rho(b_i)$ in \eqref{eq:model}. The first state averages to $I/k$. Averaging removes all mixed terms except those with equal indices, producing the asserted Choi matrices.
\end{proof}

For the anticommuting $G_j$, the ensemble criterion in \cite[Theorem~1]{mfp} gives precisely the nonnegative unit ball of jointly measurable sharpness vectors. Indeed, each vector of absolute expectations lies in that ball, and any vector in the ball with nonnegative entries is realized by a single $\rho(u)$. In \eqref{eq:crit}, the vector $(\sqrt{w_j})_j$ lies in the same ball. The extra constraint is that, for each $i$, the ratios $c_{ij}/\sqrt{w_j}$ must fit together as expectations of a single output state. This constraint couples all retained coordinates in each row.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set $d_j=1-\mathbf 1_{\{j\in H\}}/h$. Averaging the left sides of \eqref{eq:crit} at $c_{ij}=v/(n-1)$ gives, for $v>0$,
\[
 \frac{v^2}{(n-1)^2}\sum_j\frac{d_j}{w_j}
 \ \ge\ \frac{v^2}{(n-1)^2}\left(\sum_j\sqrt{d_j}\right)^2
 =\frac{v^2}{(n-1)^2}\left(n-h+\sqrt{h(h-1)}\right)^2 .
\]
Taking $w_j$ proportional to $\sqrt{d_j}$ attains equality and makes all the constraints equal by symmetry. The zero-visibility case is immediate. Strict decrease of $v_h$ follows since $h-\sqrt{h(h-1)}=1/(1+\sqrt{1-1/h})$ decreases strictly.

For the upper bound at $v=1$, draw an unordered pair $\{a,b\}$ uniformly from $[n]$ before the delay. In a basis depending only on that pair, $G_a=Z_{\rm P}\otimes I$ and $G_b=X_{\rm P}\otimes I$. To construct the basis, pair each member of an orthonormal basis of the positive eigenspace of $G_a$ with its image under $G_b$. Retain the first qubit and the classical pair label, discarding the remaining factor.

On learning $i$, select uniformly from $\{a,b\}\setminus\{i\}$. Symmetry makes the selected index uniform on $[n]\setminus\{i\}$. Measuring its Pauli on the qubit implements the corresponding input measurement exactly. Preparing the indicated eigenstate mixture completes $\mathcal A_j$ and hence, after averaging, $\Ch_i^1$. Replacement realizes the remaining visibilities. The lower bound used only the means, whereas both constructions implement the channels.
\end{proof}

\paragraph{The role of the classical label.}
Suppose the only link is a $D$-dimensional system, with no classical side information or shared randomness. Exact channel implementation then requires $\Ch_i^v=\mathcal D_i\circ\mathcal E$ for a common channel $\mathcal E$. The range of $\mathcal E^*$ contains $I$ and, by \eqref{eq:choi},
\[
  (\Ch_i^v)^*(G_j)=\frac{v}{n-1}G_j\qquad (j\ne i).
\]
If $h\ge2$, every $j$ is retained for some $i\in H$. For $v>0$ the range therefore contains $n+1$ linearly independent matrices, so $D^2\ge n+1$. Thus for $h\ge2$, $v>0$ and $n\ge4$, a qubit alone cannot implement the channels. This dimension argument uses the full channel identities. The retained means alone do not impose those identities.

\section{Joint laws and fixed outputs}\label{sec:joint}

A stronger constraint on the decoder is to prepare $B$ before learning $i$. The following result separates that constraint from both a classical answer table and a classical memory with adaptive preparation.

\begin{proposition}\label{prop:joint}
For $H=[n]$ the laws \eqref{eq:target} are marginals of one probability law for every $v$. At $v=1$ the extension is unique. A single quantum channel independent of $i$ realizes the laws for every $v$. A single entanglement-breaking channel does so exactly for $v\le(n-1)/n$.
\end{proposition}

\begin{proof}
Write $t=1/(n-1)$. At $v=1$ all proper sign moments are specified. Fourier expansion on the sign cube therefore leaves only the coefficient of $\prod_j s_j$ free. Nonnegativity on strings with zero or one positive entry gives opposite bounds forcing that coefficient to be $(-1)^nt$. Thus
\begin{equation}\label{eq:joint}
 P(s)=2^{-n}\left(1+t\sum_{j=1}^n s_j+(-1)^n t\prod_{j=1}^n s_j\right).
\end{equation}
For $r$ positive entries, $2^n P(s)=t(2r-1+(-1)^r)\ge0$. Summing out any entry gives \eqref{eq:target}. Mixing with the uniform law covers smaller $v$.

Replace the signs in \eqref{eq:joint} by the commuting $S_j$ and change the prefactor to $k^{-2}$. This gives
\begin{equation}\label{eq:fixed}
 J_*=\frac1{k^2}\left(I+t\sum_{j=1}^n S_j+(-1)^nt\prod_{j=1}^n S_j\right).
\end{equation}
Each joint sign projector has trace $k^2/2^n$, by expanding its product and using tracelessness. Hence $J_*$ is positive and has law \eqref{eq:joint}. Both marginals are $I/k$ by the same trace argument. It defines a channel, which can again be mixed with replacement.

For any separable state the sum of the absolute parity means is at most one. It suffices to check a product term, where $\sum_j|r_j b_j|\le\|r\|_2\|b\|_2\le1$. A fixed output must have all $n$ means $v/(n-1)$, giving the bound. Uniformly mixing all $n$ channels $\mathcal A_j$ attains it, and dilution finishes the proof.
\end{proof}

Uniqueness in Proposition~\ref{prop:joint} concerns the signs. In particular, at $v=1$ an entanglement-breaking channel chosen for one specified omission must give zero mean to that omitted parity, since the retained means exhaust the separable bound. The common channel \eqref{eq:fixed} gives that parity mean $t$. Equal retained data need not identify the prediction for an unmeasured comparison.

For completeness, $J_*$ has positive partial transpose exactly for $n\equiv0,1\pmod4$. Transposing $R$ replaces each $S_j$ by $G_j\otimes G_j$ and inserts $(-1)^{n(n-1)/2}$ in the product term by order reversal. The new commuting generators again have every sign string in their joint spectrum. A negative extra sign gives a negative eigenvalue on the all-minus string. A positive sign preserves the spectrum. For even $n$ compare the Clifford-state calculation in \cite[Eqns.~(4.88)--(4.90)]{js}.

\subsection{A score for a trusted experiment}\label{sec:score}

Let $X$ be uniform on $[n]$ and score one trial by $W=\sum_{j\ne X}s_j$. The target has $\E W=v$. For a fixed label in \eqref{eq:model}, the conditional mean satisfies
\begin{equation}\label{eq:score}
 \E[W\mid\lambda]\le\frac1n\sum_i\|r_{-i}\|_2
 \le\left(\frac1n\sum_i\|r_{-i}\|_2^2\right)^{1/2}
 =\sqrt{\frac{n-1}{n}}\,\|r\|_2 .
\end{equation}
Proposition~\ref{prop:ellipsoid} attains the ceiling. For a fixed classical preparation the corresponding ceiling is $(n-1)/n$ by the separable bound.

For $n=3$ the source uses two entangled qubit pairs. A Bell measurement on each reference-output pair suffices, since the single-pair Pauli parities commute and their products give \eqref{eq:parities}. The mean fraction of positive retained signs is $1/2+\E W/4$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Implementation & Mean score & Mean positive fraction\\
\midrule
Fixed entanglement-breaking channel & $\le 2/3$ & $\le 2/3$\\
Classical memory, adaptive preparation & $\le\sqrt{2/3}$ & $\le 0.70413$\\
Qubit and pair label at $v=1$ & $1$ & $0.75$\\
\bottomrule
\end{tabular}
\end{center}
The last line is a target value. Larger scores can occur outside the target family.

For $n=3$, fix the number of trials $N$ in advance. Suppose the source and choices are fresh and the classical model holds conditional on each preceding trial history. Since $-2\le W\le2$, the conditional Hoeffding bound gives
\[
 \Pr\{\overline W\ge\sqrt{2/3}+\epsilon\}\le \exp(-N\epsilon^2/8),\qquad\epsilon>0 .
\]
Indeed the centered conditional moment generating function is bounded by $\exp(2u^2)$ at argument $u$, and iteration followed by optimization gives the claim. For $N=10{,}000$ and $\overline W\ge0.90$ the upper bound is below $0.00017$. This calculation counts one observation per trial and assumes trusted preparation and readout. It does not allow postselection on successful trials. A device allowed simply to print the signs could sample \eqref{eq:joint} directly.

\section{Measurements confined to the output}\label{sec:single}

What if the decoder need only report an outcome of a requested measurement on $B$? The verifier can request any finite-outcome POVM and any channel index. For $n\ge3$ one early measurement suffices even at unit visibility.

\begin{theorem}\label{thm:parent}
For $n\ge3$, the effects $(\Ch_i^v)^*(F_y)$, grouped into POVMs as $i$ and the output POVM $F=(F_y)_y$ vary, all arise by classical postprocessing of a single input POVM. This holds simultaneously for $0\le v\le1$. For $v>v_n$ no such model can use normalized responses depending at each label only on $i$, $v$ and the individual effect $F_y$.
\end{theorem}

\begin{proof}
Drop zero effects. Set $\alpha_y=\Tr F_y/k$, $b_{yj}=\Tr(F_yG_j)/\Tr F_y$ for $j\ne i$ and $b_{yi}=0$. The vectors have norm at most one, $\sum_y\alpha_y b_y=0$ and $\sum_y\alpha_y=1$. By \eqref{eq:choi},
\[
 (\Ch_i^v)^*(F_y)=\alpha_y\left(I+\frac{v}{n-1}\sum_j b_{yj}G_j\right).
\]
Choose a uniform three-element subset $T=\{t_1<t_2<t_3\}$ of $[n]$. The qubit effects $\alpha_y(I+\sum_{\ell=1}^3 b_{y t_\ell}\sigma_\ell)$ form a POVM, with $\sigma_\ell$ the three Pauli matrices. The noisy-qubit compatibility theorem \cite{renner,zc} gives one parent POVM for all such measurements with the three coefficients multiplied by $1/2$.

Apply the unital linear map $I\mapsto I$, $\sigma_\ell\mapsto G_{t_\ell}$ to the parent effects. The map is positive by the squared-norm identity. Positivity suffices because only POVM effects and linear postprocessing identities are being mapped. Retain $T$ as part of the parent outcome. Averaging the simulated effects over triples multiplies every coefficient by $3/(2n)$. Since $3/(2n)\ge1/(n-1)$ for $n\ge3$, mixing the responses with the probabilities $\alpha_y$ gives the desired family.

Finally, fix $i,v$ and a parent outcome. Suppose the response is a function $f(E)$ of an individual effect. Normalization on $(E,F,I-E-F)$ and $(E+F,I-E-F)$ forces additivity whenever $E+F\le I$. Positivity and rational approximation give real homogeneity on the effect interval. Thus $f$ extends to a positive linear functional with $f(I)=1$, so $f(E)=\Tr(\sigma E)$ for a state $\sigma$. For a continuous parent, the state depends measurably on its outcome since finitely many spanning effects determine the state. Such responses would provide a classical preparation model for the channels, contradicting Theorem~\ref{thm:main} when $v>v_n$.
\end{proof}

The parent may have continuous outcomes. For a fixed finite menu of finite-outcome tests it can be made finite by jointly sampling all the response functions conditional on its outcome. Above threshold the responses must be allowed to depend on the whole measurement. The existence of the parent therefore makes no claim of measurement noncontextuality.

\paragraph{The two-parity case.}
For $n=2$ and both omissions, the output measurements admit one parent exactly when $v\le1/\sqrt2$. Indeed, measuring the sole retained $G_j$ on the output pulls back to the input effects $(I\pm vG_j)/2$. A common parent for these two binary POVMs would implement both channels by preparing $\rho(\pm e_j)$ on the corresponding sign. Conversely a classical encoder for the channels simulates every output measurement. Theorem~\ref{thm:main} gives the stated threshold. At $v=1$ a parent would have to measure two anticommuting observables sharply at once.

\section{The cost of dependence on the choice}\label{sec:dependence}

We now relax precisely one part of \eqref{eq:model}. The reference state at a given label stays fixed, but the distribution of the label may depend on the uniform choice $X$. Thus
\begin{equation}\label{eq:relaxed}
 \omega_i=\sum_\lambda p(\lambda\mid i)\rho_\lambda\otimes\sigma_{i\lambda},
 \qquad \sum_\lambda p(\lambda\mid i)\rho_\lambda=I/k \quad(i\in[n]).
\end{equation}
Any information needed to specify $\rho_\lambda$ belongs to $\lambda$. This is a statistical model. The label can be hidden, and there is no assumption that it is an accessible record. We measure dependence by $I(X;\lambda)$ in bits, as in the analysis of measurement dependence in Bell models \cite{hall}. Here the constraint is a decomposition into physical product states.

\begin{theorem}\label{thm:ideal}
For the full family \eqref{eq:target} at $v=1$, the minimum of $I(X;\lambda)$ in \eqref{eq:relaxed} is $\log_2(n/(n-1))$. Any two distinct conditional label laws have total variation distance at least $1/(n-1)$. Both bounds are attained simultaneously.
\end{theorem}

\begin{proof}
For each $i$ the conditional mean score is one. Each product term contributes at most
$\langle r_{-i},b_{i,-i}\rangle\le\|r_{-i}\|_2\le1$, where $b_{i,-i}$ denotes the retained part of $b_i$. Equality forces, almost surely given $X=i$,
\begin{equation}\label{eq:saturate}
 \|r\|_2=1,\qquad r_i=0,\qquad b_i=r .
\end{equation}
In particular, a label can occur for at most $n-1$ choices. Hence $H(X\mid\lambda)\le\log_2(n-1)$. For $j\ne i$, the bounded function $r_j^2$ has mean $1/(n-1)$ given $X=i$ and zero given $X=j$. This gives the variation bound.

Take $\lambda=(J,B_0)$, with $J$ uniform outside $i$ and $B_0$ an independent fair sign. Use $\rho(B_0 e_J)^{\trans}$ and $\rho(B_0 e_J)$ as the two states. They give \eqref{eq:choi} after averaging. The posterior of $X$ is uniform outside $J$, and two distinct conditional label distributions differ only on their two excluded indices.
\end{proof}

The sets $\{\lambda:\|r\|_2=1,\ r_i=0\}$ have full conditional probability for their respective $i$ and empty common intersection. In any coupling of the $n$ conditional label laws the probability that all labels agree is zero. This statement concerns labels in \eqref{eq:relaxed}. The signs themselves have the joint law \eqref{eq:joint}.

\subsection{Arbitrary visibility}

Let $u$ denote the uniform probability vector on $[n]$ and write $D(q\|u)=\sum_i q_i\ln(nq_i)$ in nats, omitting zero terms.

\begin{proposition}\label{prop:cost}
For $0\le v\le1$ the minimum dependence in bits is
\begin{equation}\label{eq:dual}
 C_n(v)=\frac1{\ln2}\sup_{a\ge0}
 \left\{av-\ln\left(\max_{x\in\Delta_n}\frac1n\sum_i e^{a\sqrt{1-x_i}}\right)\right\}.
\end{equation}
The value is the same for the retained means, the full laws and the states \eqref{eq:choi}. It vanishes precisely for $v\le v_n$.
\end{proposition}

\begin{proof}
For each label let $q_i=\Pr(X=i\mid\lambda)$ and set $x_j=r_j^2/\|r\|_2^2$ if $r\ne0$, choosing $x\in\Delta_n$ arbitrarily otherwise. The conditional mean score is bounded by
\[
 w(q,x)=\sum_i q_i\sqrt{1-x_i}.
\]
The information cost in nats is the average of $D(q\|u)$.

Conversely, take any $q,x\in\Delta_n$. Choose a uniform permutation $\pi$ and independent fair signs $z_j$ as the label. Given that label draw $X$ with posterior $\pi q$, so $X$ is uniform. Take $r_j=z_j\sqrt{(\pi x)_j}$. For choice $i$ zero the $i$th coordinate of $r$ and normalize the remaining vector to obtain $b_i$, taking zero when the vector vanishes. Use the states $\rho(r)^{\trans}$ and $\rho(b_i)$. The signs are still fair and independent conditional on $X,\pi$. Averaging removes all terms except the identity and matched parities. Their coefficients sum to $w(q,x)$ after averaging over choices and labels. Permutation symmetry makes every retained coefficient $w(q,x)/(n-1)$ conditional on any given choice. This realizes \eqref{eq:choi} at visibility $w(q,x)$ with cost $D(q\|u)$ in nats.

The attainable mixtures of these pairs form the compact convex hull of $(w(q,x),D(q\|u))$. A mixture index independent of $X$ can be included in the label. Replacing $B$ by $I/k$ at random reduces the score freely. The minimum cost is therefore the least second coordinate in that hull with first coordinate at least $v$. By supporting lines this closed convex nondecreasing function equals
\[
 \sup_{a\ge0}\bigl\{av-\max_{q,x}\bigl[a w(q,x)-D(q\|u)\bigr]\bigr\}
\]
in nats, allowing a limiting slope at $v=1$. For fixed $x$, the maximizing $q$ is proportional to $e^{a\sqrt{1-x_i}}$, as follows by subtracting its relative entropy from the log partition function. This gives \eqref{eq:dual}. Zero cost means independence, so Theorem~\ref{thm:main} gives the zero set.
\end{proof}

The inner maximization can be reduced to one real variable and a finite list of supports. For $a>0$ put $f(x)=e^{a\sqrt{1-x}}$. On $(0,1)$ the sign of $f''(x)$ is that of $a\sqrt{1-x}-1$. At a maximum with at least two positive coordinates their derivatives are equal by variations on that face. There are at most two distinct positive values. If there are two, the smaller lies on the strictly convex part and cannot occur twice, since transferring mass between two such entries would increase the sum. For support size $l\ge2$ it thus suffices to check one value $y\in[0,1/l]$ and $l-1$ entries equal to $(1-y)/(l-1)$, with all remaining entries zero. Vertices complete the list.

\section{An accessible earlier record}\label{sec:log}

Let $L$ be a finite classical record available before the choice and included in $\lambda$. Require the whole earlier state of $L,R$ to be independent of $X$. Equivalently, for every $i,\ell$,
\begin{equation}\label{eq:archive}
 \sum_{\lambda:L=\ell}p(\lambda\mid i)\rho_\lambda
   =p_\ell\tau_\ell,\qquad \sum_\ell p_\ell\tau_\ell=I/k .
\end{equation}
Here $\tau_\ell$ are states, and we omit zero-probability entries. Independence of each marginal separately would be weaker. For example, in the attaining model of Theorem~\ref{thm:ideal} the sign $B_0$ alone is fair, yet the reference given $B_0=b$ and $X=i$ has state $k^{-1}(I+b\sum_{j\ne i}G_j^{\trans}/(n-1))$.

\subsection{A bound determined by conditional means}

Retain the unconditioned target \eqref{eq:target} at unit visibility. Define
\[
 c_{ij\ell}=\E[s_j\mid X=i,L=\ell]\quad(j\ne i),\qquad c_{ii\ell}=0 .
\]

\begin{theorem}\label{thm:log}
In any model satisfying \eqref{eq:relaxed} and \eqref{eq:archive}, the numbers $c_{ij\ell}$ form a probability vector over $j$ for each $i,\ell$. Define $J'$ by the observed conditional distribution
$\Pr(J'=j\mid X=i,L=\ell)=c_{ij\ell}$. Then
\begin{equation}\label{eq:obs}
 I(X;\lambda)\ge I(X;J'\mid L).
\end{equation}
Conversely, fix $p_\ell$ and any such probability vectors averaging to the required retained means. If the specified conditional laws are
\begin{equation}\label{eq:linlaw}
 2^{1-n}\left(1+\sum_{j\ne i}c_{ij\ell}s_j\right),
\end{equation}
the bound is tight with $\tau_\ell=I/k$. Here only the laws and record probabilities are prescribed.
\end{theorem}

\begin{proof}
By \eqref{eq:saturate}, $c_{ij\ell}=\E[r_j^2\mid X=i,L=\ell]$. Sample an auxiliary index from the label with probabilities $r_j^2$, independently of $X$ conditional on $\lambda$. It realizes exactly the specified law of $J'$. Since $L$ is a function of $\lambda$ independent of $X$, data processing gives \eqref{eq:obs}.

For attainment, sample $(L,J')$ given $i$ with probabilities $p_\ell c_{ij\ell}$ and include an independent fair sign in the label. Use the signed single-axis states of Theorem~\ref{thm:ideal} at $J'$. The sign average protects $R$ even given $L,X$ and yields \eqref{eq:linlaw}. The sign contributes no information about $X$.
\end{proof}

The observable index law in \eqref{eq:obs} assigns no trajectory to the input.

\pagebreak[3]
\begin{example}[An ordered pair]\label{ex:priority}
Print a uniformly random ordered pair $L=(a,b)$ of distinct indices before encoding. Retain its qubit as in Theorem~\ref{thm:main}. After choice $i$, use the first retained index $j_L(i)$, namely $a$ if $i\ne a$ and $b$ otherwise. Averaging over $L$ selects uniformly outside $i$. The earlier state of $L,R$ is independent of $i$.

Given $L$ and $X=i$ the tested state is $(I+S_{j_L(i)})/k^2$, so the selected parity is always positive. At a fixed entry the label in \eqref{eq:relaxed} requires $r=\pm e_b$ if $i=a$ and $r=\pm e_a$ otherwise. The supports are disjoint.

Theorem~\ref{thm:log} gives the exact cost $h_2(1/n)$, where $h_2(p)=-p\log_2p-(1-p)\log_2(1-p)$ with zero terms omitted. Indeed $J'$ records just whether $X=a$ given $L$. At $n=3$ the cost rises from $0.585$ to $0.918$ bits although the entry itself carries no information about $X$.

Let $Y$ be the selected sign. For a choice-independent classical memory,
\[
 \E[Y\mid L=(a,b)]\le\E\left[\left.\frac{(n-1)|r_a|+|r_b|}{n}\,\right|\,L=(a,b)\right]\le\frac{\sqrt{(n-1)^2+1}}{n}.
\]
Opposite reference vectors along $(n-1)e_a+e_b$, normalized and used equiprobably, attain the bound with the correspondingly signed output axis. At $n=3$ this gives a positive fraction of at most $0.87268$ against the ideal value one. The common sign law of Proposition~\ref{prop:joint} concerns the data averaged over the entry. Given $L$, a retained parity can have different means for different omissions.
\end{example}

\subsection{How well can the record predict the index?}

\begin{proposition}\label{prop:trade}
Let $n\ge3$ and $a=\sum_\ell p_\ell\max_j\Pr(J'=j\mid L=\ell)$. Then $1/n\le a\le(n-1)/n$. Over all records and decompositions obeying \eqref{eq:archive} with the prescribed unconditioned ideal laws and fixed $a$, the least dependence in bits is
\begin{align}
 I_{\min}(a)&=h_2(a)+(1-a)\log_2(n-1)-\frac1n\log_2(n-1)\notag\\
 &\quad-\frac{n-1}{n}\left[h_2(z)+(1-z)\log_2(n-2)\right],
 \qquad z=\frac{na}{n-1} .\label{eq:trade}
\end{align}
\end{proposition}

\begin{proof}
Let $G$ be an optimal guess from $L$. Uniform guessing gives the lower bound. Since $G$ is independent of $X$, it equals the excluded index $X$ with probability $1/n$, giving the upper bound. Data processing yields $I(X;\lambda)\ge I(X;G,J')$.

Average the conditional law of $(G,J')$ given $X$ over simultaneous permutations of the three indices. Mutual information cannot increase by convexity in that conditional law, and $\Pr(G=J')$ stays $a$. Now $G$ is uniform independent of $X$. If $X=G$, $J'$ is uniform outside $G$. Otherwise $J'=G$ with probability $z$ and on failure is uniform outside $\{X,G\}$. Computing $H(J'\mid G)-H(J'\mid X,G)$ gives \eqref{eq:trade}.

Conversely use this symmetric law with $L=G$. The conditional law of $J'$ given $X$ is uniform outside $X$ by symmetry, and guessing $G$ is optimal because $a\ge1/n$. The construction in Theorem~\ref{thm:log} attains equality.
\end{proof}

At the minimum in Theorem~\ref{thm:ideal}, the posterior given each label is uniform on exactly $n-1$ choices. Thus $r=\pm e_{J'}$ almost surely. The posterior depends only on $J'$, so $\Pr(X=i\mid L)=(1-\Pr(J'=i\mid L))/(n-1)$. Independence forces $J'$ to be uniform given $L$. Also $\E[r_i\mid L,X]$ is independent of $X$ by \eqref{eq:archive} and vanishes at $X=i$. Hence both signs are equiprobable given $J',L$. At minimum dependence the record reveals nothing about this signed axis.

\section{What the test can establish}\label{sec:interpretation}

Wheeler's delayed-choice question \cite{wheeler} motivates a distinction between listing answers and retaining the ability to produce them. The sign table \eqref{eq:joint} exists at every size. For $n\ge3$ a classical record also suffices for separate finite-outcome measurements on the output. Requiring a state for a joint test with the reference adds constraint \eqref{eq:crit}. Example~\ref{ex:priority} holds a readable entry fixed and quantifies the dependence a classical description would still require.

A general dilation argument limits the causal interpretation. Consider a single later laboratory with choice $x$ and result $a$. Suppose the completely positive maps $\mathcal T_{a|x}$ from the input to the protected archive sum to the same channel $\mathcal T$ for every choice. Then there is a forward realization with unrestricted quantum memory \cite[Proposition~1]{ji}. We give the short argument to specify which equality is needed.

Use unnormalized Choi matrices here and factor $J(\mathcal T)=KK^\dagger$ with $K$ of full column rank. For its Moore--Penrose inverse $K^+$ let
\[
 D_{a|x}=K^+J(\mathcal T_{a|x})(K^+)^\dagger .
\]
For each $x$ these form a POVM. Positivity and the common sum imply range inclusion, hence $K D_{a|x}K^\dagger=J(\mathcal T_{a|x})$. Use the columns of $K$ as vectorized Kraus operators in a dilation of $\mathcal T$. Release the archive, retain the environment and measure $D_{a|x}^{\trans}$ there on learning $x$. This produces the specified maps.

The hypothesis concerns equality of the entire archive channel, including reference correlations. Equality of a few measured frequencies need not imply it. In our example the qubit and the classical pair label already supply a forward explanation. The costs in Sections~\ref{sec:dependence} and~\ref{sec:log} quantify a constraint on a classical description. They identify neither the direction of a causal influence nor a unique earlier history. For related causal questions in delayed-choice experiments see \cite{chaves}.

\section*{Methodology and reproducibility}
Ryan Werner Bastek initiated and directed the investigation. OpenAI's ChatGPT and Codex formulated the model, developed the proofs, searched the literature, drafted the manuscript and wrote and ran the checks. Bastek supplied a review by Anthropic's Claude that examined the proofs and numerical examples, identified related work and prompted corrections to the citations and the description of classical memory. No independent human expert review or formal proof verification is claimed.

Run \texttt{python anc/checks.py} with Python 3.10 or later and NumPy. The file \texttt{anc/checks.log} records the output. The script checks finite instances of the sign laws and thresholds. For $2\le n\le6$ it reconstructs the Choi matrices of the qubit protocol with its classical pair label. For Theorem~\ref{thm:parent} it checks the triple averaging coefficients. For Proposition~\ref{prop:cost} it checks the Gibbs identity and permutation construction, leaving the outer optimization to the proof. For Proposition~\ref{prop:trade} it evaluates the attaining distributions, while optimality follows from the symmetry argument.

\end{document}